\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Feature complexity of linear attention for the softmax kernel}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Feature complexity of linear attention]{Feature complexity of linear attention for the softmax kernel}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\subjclass[2020]{Primary 41A50, 68T07; Secondary 41A10, 65D15}
\keywords{linear attention, softmax attention, KV cache compression, relative approximation, Gaussian kernel, minimax recovery}
\hypersetup{pdfkeywords={linear attention, softmax attention, KV cache compression, relative approximation, Gaussian kernel, minimax recovery}}
\begin{document}
\begin{abstract}
How many linear features suffice to answer every softmax query?
On the Euclidean unit ball in fixed dimension $s$, at logit radius
$R$ and error $\varepsilon\le1/2$, the minimum number has order
$(1+\sqrt{RL}+L/\log(2+L/R))^s$, where $L=\log(1/\varepsilon)$.
We obtain the leading constant in the high precision regime.
For any positive continuous kernel the minimax error from a fixed
feature space equals the best uniform relative approximation error.
A rescaled quotient attains it. The converse applies to arbitrary
nonlinear decoders and uses at most one more key than the dimension
of the feature space.
\end{abstract}
\maketitle

\section{The minimax error}

Linear attention stores feature sums in place of the entire sequence
\cite{linear}. How accurately can \emph{any} decoder answer a query from
these sums? Bounding the numerator and denominator separately can
lose a factor even for one scalar value. The two errors arise from the
same reweighting. We exploit that constraint to obtain the optimal
constant. The information allowed here differs from a selected subset
of tokens as in attention coresets \cite{core}.

Let $K$ be compact Hausdorff, $0<f\in C(K,\mathbb R)$, and let
$V\subset C(K,\mathbb R)$ have finite dimension $d$ and contain $1$.
A cache consists of finitely many $x_i\in K$, weights $w_i>0$ of
sum one and vectors $v_i$ in the unit ball of a nonzero real normed
space $B$. Write
\[
  M(g)=\sum_i w_i g(x_i),\qquad L(g)=\sum_i w_i g(x_i)v_i.
\]
At a given query the desired answer is $T=L(f)/M(f)$. Ordinary
softmax uses $f(x)=\exp(\langle q,x\rangle)$ after incorporating the
temperature in $q$. The stored data are $M|_V,L|_V$, specified by
$d$ scalar and $d$ vector sums. We allow arbitrary positive weights,
as arise, for example, from additive attention biases.

\begin{theorem}\label{thm:recovery}
Put
\[
 e=\min_{p\in V}\|1-p/f\|_\infty .
\]
Over all caches, the infimum of the worst-case norm error among
functions of the stored data is $e$. If $p$ attains the minimum, the
decoder
\begin{equation}\label{eq:decode}
             D=(1-e^2)\frac{L(p)}{M(p)}
\end{equation}
attains this error. For $e>0$ two indistinguishable caches on the
same set of at most $d+1$ keys have answers at distance $2e$.
\end{theorem}

\begin{proof}
The minimum exists by finite dimensionality and is less than one by
testing a sufficiently small positive constant. The case $e=0$ is
immediate. Set $a=1-e$, $b=1+e$, $c=ab$. Give index $i$ probability
$w_i f(x_i)/M(f)$, write $S=p(x_i)/f(x_i)$ and put $z=\mathbb E S$.
Then $a\le S\le b$, and
\[
 \|T-D\|\le \mathbb E|1-cS/z|
 \le \frac{(b-z)|1-ca/z|+(z-a)|1-cb/z|}{b-a}.
\]
The last inequality is the secant bound for a convex function. If
both endpoint expressions inside the moduli have the same sign the
answer is $1-c=e^2$. Otherwise the last fraction equals
\[
             \frac{1+c-z-c^2/z}{e}\le \frac{1-c}{e}=e.
\]
This also works with any certified relative error $e<1$ for the
chosen $p$.

For the converse take a basis $g_1,\ldots,g_d$ of $V$ and write
$G=(g_1,\ldots,g_d)$. On the contact set $|1-p/f|=e$ let $\sigma$
be the sign of $1-p/f$. The convex hull of the vectors
$\sigma(x)G(x)/f(x)$ there contains zero. Indeed a strictly separating
linear functional would give $h\in V$ with $\sigma h/f>0$ uniformly
on that set. By continuity this sign and a positive lower bound persist
in a neighbourhood of the contacts where the residual stays away from
zero. On its compact complement there is strict slack. Thus $p+t h$
improves the approximation for small $t>0$.

By Carath\'eodory's theorem there are at most $d+1$ contacts $x_i$
and positive coefficients $\lambda_i$ of sum one such that
\[
 \sum_i\lambda_i\sigma_i g(x_i)/f(x_i)=0\quad(g\in V),\qquad
 \sum_i\lambda_i\sigma_i=e.
\]
The second identity follows by subtracting the first with $g=p$.
Choose $w_i$ proportional to $\lambda_i/f(x_i)$. With any unit $u\in B$,
use the values $\sigma_i u$ in one cache and $-\sigma_i u$ in the
other. Both vector summaries vanish and the scalar summaries coincide.
Their answers are $eu$ and $-eu$. The triangle inequality proves the
claim.
\end{proof}

\begin{corollary}[Ordinary unweighted caches]\label{cor:unweighted}
Suppose every token has the same initial weight, keys may repeat and
the length $N$ is known. The worst-case minimax error $e_N$ satisfies
\[
        e\frac{N-d-1}{N-d-1+(d+1)\max_K f/\min_K f}
        \ \le\ e_N\ \le\ e,\qquad N>d+1.
\]
In particular the minimax error over all finite lengths is still $e$.
\end{corollary}
\begin{proof}
Use the contact caches above, with $h\le d+1$ keys and normalized
weights $w_i$. Put $M=N-h$. Give key $i$ initially
$\lceil Mw_i\rceil$ copies and distribute any spare copies arbitrarily,
for a total multiplicity $n_i$. Replace its value in each cache by
$Mw_i/n_i$ times the original. All vector sums still vanish.
The ratio of the resulting answer to the original one in each direction
is
\[
 \frac{M\sum_i w_i f(x_i)}{\sum_i n_i f(x_i)}
 \ge \frac{M\min_K f}{M\min_K f+h\max_K f}.
\]
This proves the lower bound by the same two-cache argument. The upper
bound uses \eqref{eq:decode} directly.
\end{proof}

\section{Shared features and relative rank}

The separating argument is classical uniform approximation
\cite{cheney}. Its consequence here is a necessity result for the
information retained by linear attention. It applies even when the
output stage can use arbitrary functions of all the stored vectors.

\begin{corollary}\label{cor:rank}
For a positive matrix $F=(f_q(x))$ on finite query and key sets, the
fewest features, counting the constant feature, giving uniform error
at most $\eta<1$ on all weighted caches and queries is
\[
  \min_{\substack{P:\ |P-F|\le\eta F}}
       \operatorname{rank}\begin{pmatrix}\mathbf 1^{\mathsf T}\\P\end{pmatrix},
\]
where the inequality is entrywise and $\mathbf1$ indexes the keys.
\end{corollary}
\begin{proof}
For a given feature space, choose a minimizing row for each query.
Theorem~\ref{thm:recovery} forces the relative inequalities. Conversely
use a basis of the augmented row space and \eqref{eq:decode}, with
$\eta$ in place of $e$, for each row.
\end{proof}

For arbitrary query families the corresponding error for a fixed
$V$ is $\sup_q\operatorname{dist}_\infty(1,V/f_q)$, by the same
argument. Each query can use its own optimizer.

\section{How many features does softmax need?}

Let $D_s(R,\varepsilon)$ denote the least dimension of one feature
space containing the constants which serves all
\[
 f_y(x)=\exp(R\langle x,y\rangle),\qquad
             \|x\|_2,\|y\|_2\le1,\quad x,y\in\mathbb R^s,
\]
with worst-case error at most $\varepsilon$ in Theorem~\ref{thm:recovery}.
The decoder can depend on $y$. The comparison constants below depend
only on $s$. The feature count excludes the dimension of the values.

\begin{theorem}\label{thm:dimension}
For $R>0$, $0<\varepsilon\le1/2$ and $L=\log(1/\varepsilon)$,
\begin{equation}\label{eq:dimension}
 D_s(R,\varepsilon)\asymp_s
 \left(1+\sqrt{RL}+\frac{L}{\log(2+L/R)}\right)^s .
\end{equation}
The upper bounds use nonnegative separated factors. If $L/R\to\infty$
and $L/\log(L/R)\to\infty$, then
\[
 D_s(R,\varepsilon)\sim\frac{1}{s!}
          \left(\frac{L}{\log(L/R)}\right)^s .
\]
The lower bounds hold even for discontinuous features and arbitrary
nonlinear decoders.
\end{theorem}

Positive random features for softmax were developed in \cite{perf}.
Wang, Li and Darve \cite{wang} study numerical rank for radial basis
kernels. Opazo \cite{opazo} considers short Boolean sequences with
a nonnegative kernel head. Here a uniform \emph{relative} criterion
is forced by allowing all caches. In particular a fixed precision
costs order $R^{s/2}$ as $R$ grows. Total-degree Taylor truncation
alone would give order $R^s$ in this regime.

\begin{proof}
By Theorem~\ref{thm:recovery}, it suffices for the upper bound to
approximate all rows to relative error $\varepsilon$. For the lower
bound it suffices to exhibit a finite square submatrix which remains
nonsingular under every entrywise relative perturbation of that size,
by Corollary~\ref{cor:rank}. Either problem is invariant under
multiplication by positive row and column factors.

\smallskip\noindent\emph{A Gaussian lattice.}
First take $L\le R$. Use the kernel $G(x,y)=e^{-R\|x-y\|^2/2}$,
obtained by diagonal scaling. Put $v=(x+y)/2$. The identity
\[
 \frac{e^{-R\|x-z\|^2} e^{-R\|y-z\|^2}}{G(x,y)}
                  =e^{-2R\|z-v\|^2}
\]
reduces the error estimate to one translated Gaussian sum. Take
$h=(C_s\sqrt{RL})^{-1}$. Periodizing the Gaussian gives
\[
 (2R/\pi)^{s/2}h^s\sum_{z\in h\mathbb Z^s}e^{-2R\|z-v\|^2}
 =\sum_{\nu\in\mathbb Z^s}
   e^{-\pi^2\|\nu\|^2/(2Rh^2)}e^{2\pi i\langle\nu,v\rangle/h}.
\]
Indeed integration over a period cube gives the Fourier coefficients
on the right by the one-dimensional Gaussian integral. Both series
converge absolutely. The nonzero terms have total modulus at most
$e^{-L}/2$ for a sufficiently large $C_s$, by multiplying the
one-dimensional sums and using $L\ge\log2$. Discard all lattice
points outside $[-1-W,1+W]^s$ with $W=C'_s\sqrt{L/R}$. The discarded
part is bounded by $e^{-RW^2}$ times the normalized sum with exponent
$-R\|z-v\|^2$, uniformly bounded by the same formula.
Choosing $C'_s$ large leaves at most $e^{-L}/2$ in the tail.
The retained sum has $O_s((1+\sqrt{RL})^s)$ separated terms.

Conversely, use equal row and column points on a grid of spacing
$h=A_s/\sqrt{RL}$ in $[0,1/\sqrt{s}]^s$, starting at zero.
Write $u=h\sqrt R$. Each one-dimensional matrix has row sums at most
$H(u)=\sum_{j\in\mathbb Z}e^{-u^2j^2/2}$. Its least eigenvalue is
at least the minimum of
\[
 g_u(t)=\sum_{j\in\mathbb Z}e^{-u^2j^2/2}e^{ijt}
 =\frac{\sqrt{2\pi}}{u}\sum_{l\in\mathbb Z}
                      e^{-(t-2\pi l)^2/(2u^2)} .
\]
For the eigenvalue assertion integrate the squared modulus of the
vector's trigonometric polynomial against $g_u(t)\,dt/(2\pi)$.
Consequently the ratio of least eigenvalue to maximum row sum of
the tensor product is at least $(\min g_u/H(u))^s$.
For $u\ge u_0(s)$ this exceeds $1/2$, by $\min g_u\ge 2-H(u)$.
For $0<u\le u_0(s)$ it is at least
$c_s\exp(-s\pi^2/(2u^2))$ by $H(u)\le1+\sqrt{2\pi}/u$.
Since $L=A_s^2/u^2$, a sufficiently large $A_s$ makes this last
bound greater than $e^{-L}$ throughout that range. Every allowed
perturbation has operator norm at most $e^{-L}H(u)^s$ by its absolute
row and column sums, whereas the original least eigenvalue is larger.
The grid gives the desired lower bound, in fact for all $R,L$.

\smallskip\noindent\emph{The high precision regime.}
Let $L\ge R$. Up to diagonal factors use
$\exp(R\langle x+\mathbf1,y+\mathbf1\rangle)$, whose exponent lies
in $[0,4sR]$. Truncation at degree $m-1$ takes
$\binom{m-1+s}{s}$ nonnegative terms. The relative remainder is a
Poisson tail and for $m\ge4sR$ is at most $(4esR/m)^m$, by the
exponential Markov bound. It suffices to take
$m=\lceil C_s(1+L/\log(2+L/R))\rceil$. Indeed for $v=L/R\ge1$,
$\log(C_s v/(4es\log(2+v)))\ge\frac12\log(2+v)$ for large $C_s$.
Add one constant feature if necessary.

For the converse, choose integer $m\ge\max(1,R)$, and index both
sets of points by $\alpha/m$ with $\alpha\in\mathbb Z_{\ge0}^s$,
$|\alpha|=\sum\alpha_i\le m$. The kernel matrix is
\[
 V_{\alpha\beta}=\prod_i z_{\alpha_i}^{\beta_i},
        \qquad z_j=\exp(Rj/m^2).
\]
We claim $\|V^{-1}\|_\infty\le(C_s m/R)^m$, with the induced
maximum norm. To interpolate data of modulus at most one, use the
Newton products $\prod_i\prod_{j<\alpha_i}(X_i-z_j)$. The coefficient
at $\alpha$ is the tensor divided difference on
$\prod_i\{z_0,\ldots,z_{\alpha_i}\}$. This follows by rectangular
Newton interpolation on each such box, since only products indexed
by $\beta\le\alpha$ contribute at its nodes. Every box is contained
in the index set. The gaps are at least $R/m^2$, so the univariate
Lagrange denominators bound this coefficient by
$(2m^2/R)^{|\alpha|}/\prod_i\alpha_i!$. Each Newton product has
coefficient sum in absolute value at most $(1+e)^{|\alpha|}$, as
$z_m\le e$. The total is at most
\[
 \sum_{j=0}^m \frac{(2(1+e)s m^2/R)^j}{j!}
       \le (C_s m/R)^m ,
\]
using $m!\ge(m/e)^m$. This proves the claim. A relative perturbation
has maximum row sum at most $\binom{m+s}{s}e^{R-L}$. Thus
\begin{equation}\label{eq:invert}
 m\log(m/R)+C_s^\prime m<L\quad\Longrightarrow\quad
 D_s(R,\varepsilon)\ge\binom{m+s}{s},
\end{equation}
for a sufficiently large positive constant $C_s^\prime$.

For $L/R$ bounded the grid lower bound already suffices. For large
$L/R$ use $m=\lfloor c_sL/\log(2+L/R)\rfloor$ in
\eqref{eq:invert}, with small $c_s>0$. If this rounds to zero
the constant feature suffices for the lower estimate. Otherwise
$m\ge R$ once $L/R$ is large. Finally put $v=L/R\to\infty$ with
$L/\log v\to\infty$. Taking $m$ asymptotic to
$(1-\delta)L/\log v$ in \eqref{eq:invert} and
$(1+\delta)L/\log v$ in the Poisson bound works for every fixed
$0<\delta<1$. Letting $\delta$ decrease to zero gives the equivalent.
\end{proof}

The dimension can also be bounded from below when the input dimension
varies. On $x,y\in\{-1/\sqrt{s},1/\sqrt{s}\}^s$, normalize the
diagonal to one. Each row has squared norm
$(1+e^{-4R/s})^s$. For a matrix $P$ with relative error at most
$\varepsilon$, $|\operatorname{tr}P|\le\sqrt{\operatorname{rank}P}
\,\|P\|_F$ by singular value decomposition. It follows that
\[
 D_s(R,\varepsilon)\ge
 \left(\frac{1-\varepsilon}{1+\varepsilon}\right)^2
 \left(\frac{2}{1+e^{-4R/s}}\right)^s.
\]
Thus a logit radius proportional to dimension needs exponentially
many features even with an unrestricted decoder.

\section{A degree-one formula}

Suppose the logit $t$ lies in $[-R,R]$, $R>0$, and only moments up
to degree one are kept. Put
\[
 h(t)=\cosh R+\frac{\sinh R}{R}t,\qquad
 t_*=1-R\coth R,\qquad H=e^{-t_*}h(t_*).
\]
Then the minimax error and a best approximant are
\begin{equation}\label{eq:linear}
 e_1=\frac{H-1}{H+1},\qquad p_1(t)=\frac{2h(t)}{H+1}.
\end{equation}
Indeed $h$ is the chord of the exponential and $h(t)e^{-t}$ equals
one at both ends. Its derivative has its unique zero at $t_*$,
necessarily interior by Rolle's theorem. The relative residual of $p_1$
takes alternating values $e_1,-e_1,e_1$ at the endpoints and $t_*$
in order. A strict improvement would force an affine difference to
change sign twice.

For keys satisfying $\|x\|_2\le1$, keep the total, the first key
moment, the mean value and the matrix $\sum_i w_i v_i x_i^{\mathsf T}$
for Euclidean values. At query $q$ take $R=\|q\|_2$ and contract
the key-dependent summaries with $q$. Formula
\eqref{eq:linear} is still sharp since the three supporting keys can
be put on the query axis. At $R=1$ it gives error below $0.234$,
where the constant feature alone gives $\tanh(1)>0.76$. For $q=0$
the mean recovers the answer.

More generally one may store all monomials through degree $m$ in
$s$ key coordinates, using $\binom{s+m}{m}$ features. Projecting to the
query axis and restricting back to it show that the problem on the unit
ball reduces to the univariate degree-$m$ relative approximation problem.
A simple certificate for the Taylor polynomial at zero is
\[
 \eta_m=\frac{e^R R^{m+1}}{(m+1)!}.
\]
Indeed the Lagrange remainder divided by $e^t$ has exponential factor
$e^{\xi-t}\le e^R$ for $\xi$ between $0$ and $t$. Whenever
$\eta_m<1$, inserting it in \eqref{eq:decode} gives the same bound on
the vector error without a separate normalization penalty.

\end{document}